\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=0.9in]{geometry}
\usepackage[hyphens]{url}
\usepackage[colorlinks=false]{hyperref}
\hypersetup{pdftitle={E-type sufficiency for the eight residual values of the Crazy Knight problem},pdfauthor={Yufeng Liu}}
\usepackage{microtype}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\CrazyAxioms}{\texttt{[propext, Classical.choice, Quot.sound]}}

\begin{document}

\title{E-type sufficiency for the eight residual values of the Crazy Knight problem}
\author{Yufeng Liu\\
Hokkaido University\\
\texttt{0009-0006-8032-7848}}
\date{Version 2, 20 December 2026}

\maketitle

\begin{abstract}
We prove by Lean formalization that each of the eight values $205$, $211$, $217$, $221$, $225$, $229$, $237$ and $241$ admits an $E$-type solution for every odd $n$ at least $k$, with $C$ equal to $1$ and $R$ read from $E$. The eight values are the values excluded by equation (6.1) of Mella and Pasotti below the bound $245$ \cite{mella-pasotti-2026}. Together with the earlier results cited here for the other admissible values up to $245$, the eight new cases complete the full range $k\le 245$.
\end{abstract}

\section{Introduction}

The conjecture of Mella and Pasotti on solutions of the Crazy Knight problem was posed in their 2023 paper and equation (6.1) in the second version of that paper dated 4 May 2026 excludes eight values of $k$ below $245$ \cite{mella-pasotti-2026}. The Crazy Knight problem on a toroidal board asks for a closed tour of the filled cells of a square array under the knight moves prescribed by two sign sequences \cite{mella-pasotti-2026}. A solution uses signs $R=(r_1,\ldots,r_n)$ and $C=(c_1,\ldots,c_n)$ with each entry equal to $-1$ or $1$. An array is cyclically $k$-diagonal when its filled cells lie in $k$ consecutive diagonals of the torus \cite{mella-pasotti-2026}. A solution is of $E$-type when $C$ is identically $1$ and $R$ is read from a set $E$ of indices by setting $r_i=-1$ for $i\in E$ and $r_i=1$ for $i\notin E$.

Mella and Pasotti posed Conjecture 2.3 in their paper on the Crazy Knight tour problem \cite{mella-pasotti-2026}. The conjecture asks for a general solution $(R,C)$, of which an $E$-type solution is a special case, and states that a cyclically $k$-diagonal array of order $n$ admits a solution if and only if $n$ and $k$ are odd integers with $n\ge k\ge 3$ \cite{mella-pasotti-2026}. Proposition 2.1 of the same paper gives the necessity direction by showing that a solution forces the number of filled cells to be odd \cite{mella-pasotti-2026}. This note does not formalize that necessity direction and uses it only as a cited result.

Equation (6.1) of Mella and Pasotti records when the conjecture already held below the bound $245$ \cite{mella-pasotti-2026}. It states that for $k\le 245$ with $k\notin \{205,211,217,221,225,229,237,241\}$ there is a solution for every cyclically $k$-diagonal array of order $n$ satisfying the necessary conditions $n\ge k\ge 3$ and $n$ and $k$ odd \cite{mella-pasotti-2026}. Eight values below $245$ remained excluded by that range statement. Those eight values are $205$, $211$, $217$, $221$, $225$, $229$, $237$ and $241$.

The cited part of that range rests on earlier work and the present note claims no credit for it. Costa, Dalai and Pasotti proved the cases $3\le k<200$ for $n>k$ \cite[Theorem~4.12]{costa-dalai-pasotti-2020}, while the totally filled case $n=k$ is covered by \cite[Theorem~3.3]{costa-dalai-pasotti-2020} and cited as \cite[Theorem~2.2]{mella-pasotti-2026}. They also proved sufficiency for odd $k\ge 3$ and odd $n\ge (k-2)(k-1)$ \cite[Theorem~4.15]{costa-dalai-pasotti-2020}. Costa, Morini, Pasotti and Pellegrini are the historical source credited for the case $\gcd(n,k-1)=1$ \cite[Proposition~3.4]{costa-morini-pasotti-pellegrini-2018}. The remaining cited part comes from Theorem 5.1 with Corollary 5.3 and Remarks 6.1 and 6.2 of Mella and Pasotti \cite{mella-pasotti-2026}.

Proposition 6.3 of Mella and Pasotti already covers the residue class $n'\equiv g\pmod{k-1}$ with $n'\ge k-1+g$ whenever $g\ge 3$ is odd and $k\equiv 1\pmod g$ holds \cite{mella-pasotti-2026}. That condition applies to at least one odd divisor $g\ge 3$ of $k-1$ for all eight values, including $g\in\{5,11,55\}$ for $221$ and $g=59$ for $237$. The illustrative table following Proposition 6.3 imposes the stronger condition $k\equiv 1\pmod{g(g+1)}$ and therefore lists six of the eight values, namely $g=3$ for $205$, $217$ and $229$, $g=5$ for $211$, $g=7$ for $225$ and $g\in\{3,5,15\}$ for $241$, while omitting $221$ and $237$ \cite{mella-pasotti-2026}. Every residue class given by Proposition 6.3 is a proper part of the full statement proved here for the same value.

This note proves by Lean formalization that each of the eight values $205$, $211$, $217$, $221$, $225$, $229$, $237$ and $241$ admits an $E$-type solution for every odd $n$ at least $k$ with $C$ equal to $1$ and $R$ read from $E$. The proof follows the reduction correspondence of Proposition 3.1 and Corollary 3.2 in Mella and Pasotti \cite{mella-pasotti-2026} and then covers the residue classes modulo $k-1$ by the coprime branch with $E=\{1\}$ and by initial-segment base points propagated in steps of length $k-1$ \cite{mella-pasotti-2026,costa-dalai-pasotti-2020}. The definitions and the full argument appear in the sections that follow.

The noncoprime residue classes use $277$ initial-segment base points in total and Table~\ref{tab:counts} gives the count for each of the eight values.

Together with the earlier results cited here for the other admissible values up to $245$, the eight new cases complete the full range $k\le 245$. The formal theorem covers sufficiency through $E$-type solutions for the eight values only. Necessity is a cited result from Proposition 2.1 and is not formalized here \cite{mella-pasotti-2026}. Values above $245$ are not treated here beyond the cited results. This note does not claim that the unrestricted conjecture is solved.

The rest of the note defines the $E$-type predicate and the reduced dynamics and then gives the first-return reduction and propagation argument. A later section treats the eight residual values through their residue classes and base points. A formalization section states the main theorem and the axiom basis. The closing discussion records the full range combination up to $245$ and the limitations stated above.

\section{Definitions and the reduced dynamics}

The proof reduces each case to base sizes by the first return of the knight through a reduced map on the indices of the main diagonal points. Let $D_i$ be the $i$th diagonal $\{(i,1),(i+1,2),\ldots,(i-1,n)\}$ of the torus with indices read modulo $n$ in $\{1,\ldots,n\}$ \cite{mella-pasotti-2026}. After renumbering the diagonals the filled cells of a cyclically $k$-diagonal array of order $n$ are the cells in $D_1,\ldots,D_k$ and we write $F(A)$ for the set of filled cells \cite{mella-pasotti-2026}. The main diagonal is $D_1$ and its points are $(d,d)$ for $1\le d\le n$.

A knight move at a filled cell goes first in the same row to the next filled cell in the direction prescribed by the row sign and then in the arrival column to the next filled cell in the direction prescribed by the column sign with all steps read cyclically along the row or column \cite{mella-pasotti-2026}. Iteration of the move gives orbits on $F(A)$. A pair of sign sequences solves the array when the orbit of every filled cell covers every filled cell \cite{mella-pasotti-2026}.

An $E$-type form uses a nonempty set $E\subseteq\{1,\ldots,n\}$ written in increasing order. Put $r_i=-1$ for $i\in E$ and $r_i=1$ for $i\notin E$ and put $c_j=1$ for every $j$ \cite{mella-pasotti-2026}. We say that $E$ solves the array in $E$-type form when this pair of sign sequences solves the array.

The return shift is the map $\theta$ on main diagonal indices given by
\[
\theta(n,k,d)=((d-1+n-(k-1))\bmod n)+1.
\]
For $d\in E$ the advance $\omega_{k,E}(d)$ is the element $k-1$ positions after $d$ in the increasing cyclic order of $E$. The reduced map $S_{n,k,E}$ on $\{1,\ldots,n\}$ is then given by
\[
S_{n,k,E}(d)=
\begin{cases}
\theta(n,k,\omega_{k,E}(d)) & d\in E,\\
\theta(n,k,d) & d\notin E.
\end{cases}
\]
We call the reduced map a single cycle when the reduced orbit of every index in $\{1,\ldots,n\}$ reaches every index in $\{1,\ldots,n\}$. This is the map $S(d)$ of equation (3.3) in Mella and Pasotti with the same return shift and the same advance in place of their symbols there \cite{mella-pasotti-2026}. The return shift subtracts $k-1$ modulo $n$ in the representatives $1,\ldots,n$ and the advance moves $k-1$ positions forward in the cyclic order of $E$.

\section{First-return reduction and propagation}

The first return of the knight and the meets property reduce an $E$-type solution to the single cycle property of the reduced map under the hypotheses used here.

\begin{proposition}
Let $k$ be odd with $3\le k\le n$ and let $E$ be a nonempty increasing subset of $\{1,\ldots,n\}$. Then $E$ solves the array in $E$-type form if and only if the reduced map $S_{n,k,E}$ is a single cycle.
\end{proposition}

The first-return law says that for each $d\in\{1,\ldots,n\}$, the orbit from $(d,d)$ reaches the main diagonal again after a positive number of steps at the point $(S_{n,k,E}(d),S_{n,k,E}(d))$ and meets no main diagonal point at any earlier positive step. The meets property says that the orbit of every filled cell reaches a main diagonal point and the orbit of that main diagonal point reaches the cell back. Compression of orbits to successive first returns gives one direction of the reduction and expansion of reduced orbits through first returns together with the meets property gives the other direction. The return law is proved in Lean under the hypotheses of the proposition and the meets property is proved in Lean for odd $k$ with $k\le n$ and nonempty $E\subseteq\{1,\ldots,n\}$. Proposition 3.1 and Corollary 3.2 of Mella and Pasotti give the same reduction correspondence in their notation \cite{mella-pasotti-2026}.

\begin{proposition}
Let $k$ be odd with $3\le k\le n$ and assume $\gcd(n,k-1)=1$. Then $E=\{1\}$ solves the array in $E$-type form.
\end{proposition}

For $E=\{1\}$, the advance is trivial on the sole element of $E$ and the reduced map agrees with $\theta(n,k,\cdot)$ at every index in $\{1,\ldots,n\}$. That map is the rotation subtracting $k-1$ modulo $n$ in the representatives $1,\ldots,n$. Under $\gcd(n,k-1)=1$, the rotation is a single cycle and the reduction proposition gives the $E$-type solution. The case $\gcd(n,k-1)=1$ is credited to Costa, Morini, Pasotti and Pellegrini as the historical source named for this case \cite{costa-morini-pasotti-pellegrini-2018}.

\begin{proposition}
Let $E=\{1,\ldots,m\}$ with $0<m\le n_0$ and assume $k-1\le n_0$. If the reduced map at size $n_0$ is a single cycle, then the reduced map with the same $E$ is a single cycle at $n_0+\lambda(k-1)$ for every integer $\lambda\ge 0$.
\end{proposition}

With $k$ odd and $3\le k\le n_0$, the reduction proposition at the larger size turns the propagated single cycle into an $E$-type solution with the same initial segment $E$ at $n_0+\lambda(k-1)$. The proof inserts one block of $k-1$ new indices at a time. Write $n$ for the current size before inserting the block $\{n+1,\ldots,n+(k-1)\}$. Each new index $y$ in the inserted block lies outside the initial segment $E$ and maps under the return shift to $y-(k-1)$. An old index keeps its old reduced image unless that image lies in the top block $\{n-(k-1)+1,\ldots,n\}$ of the old range. In that case, the new map sends it to the old image plus $k-1$ and the next step returns it to the old image. Surjectivity of the old single cycle supplies a predecessor for every new index. Iterating one insertion gives the single cycle at every $n_0+\lambda(k-1)$ by induction on $\lambda$.

Theorem 2.4 of Mella and Pasotti \cite{mella-pasotti-2026} and the journal proposition cited there as Proposition 4.10 and numbered Proposition 4.11 in the journal version \cite{costa-dalai-pasotti-2020} extend a solution under the sign hypotheses stated there to the larger sizes. The proposition proved here states only the initial-segment form for the reduced map itself and its hypotheses are $0<m\le n_0$ together with $k-1\le n_0$ and the single cycle assumption at $n_0$. No wider same-$E$ propagation is claimed.

\section{The eight residual values}

Every odd $n\ge k$ writes uniquely as $n=(k-1)+r+\lambda(k-1)$ with $k$ odd, $\lambda\ge 0$, and $r$ odd satisfying $1\le r\le k-2$. Fix one of the eight values of $k$ in this section. The integer $r$ is the residue of $n-(k-1)$ modulo $k-1$ and the base size for the class is $n_0=(k-1)+r$. Coprime in this section means $\gcd(r,k-1)=1$ for the residue $r$.

The coprime residue classes are covered by $E=\{1\}$ through the preservation of coprimality under steps of length $k-1$. Indeed, $\gcd(n,k-1)=\gcd(r,k-1)$ for $n=n_0+\lambda(k-1)$ and the coprime proposition applies at size $n$ when $\gcd(r,k-1)=1$.

The noncoprime residue classes are covered by initial-segment base points at the minimal odd size $n_0=(k-1)+r$ of the class. For each odd $r$ with $1\le r\le k-2$ and $\gcd(r,k-1)>1$, there is an integer $m$ with $0<m\le n_0$ such that the reduced map for $E=\{1,\ldots,m\}$ is a single cycle at size $n_0$. The propagation proposition then gives an $E$-type solution with the same initial segment at every size $n_0+\lambda(k-1)$ in the class. The coprime and noncoprime branches together give an $E$-type solution for every odd $n\ge k$.

For the eight values, the noncoprime classes require the base point counts in Table~\ref{tab:counts} and their sum is $38+57+36+30+16+42+2+56=277$.

\begin{table}[t]
\centering
\caption{Odd residue classes modulo $k-1$ for the eight values split into coprime classes handled by $E=\{1\}$ and noncoprime classes handled by initial-segment base points}
\begin{tabular}{lrrr}
$k$ & Coprime classes & Noncoprime classes & Odd residues\\
\hline
$205$ & $64$ & $38$ & $102$\\
$211$ & $48$ & $57$ & $105$\\
$217$ & $72$ & $36$ & $108$\\
$221$ & $80$ & $30$ & $110$\\
$225$ & $96$ & $16$ & $112$\\
$229$ & $72$ & $42$ & $114$\\
$237$ & $116$ & $2$ & $118$\\
$241$ & $64$ & $56$ & $120$\\
\hline
Total & $612$ & $277$ & $889$\\
\hline
\end{tabular}
\label{tab:counts}
\end{table}

The sparsest case is $k=237$ with the two noncoprime residues $r=59$ and $r=177$. The corresponding base sizes are $n_0=295$ and $n_0=413$ and both use the initial segment $\{1,\ldots,62\}$, certified in \path{Proofs/Crazy_K237.lean} as listed in Section 5. The two branches together give the stated $E$-type solution for every odd $n\ge k$ and for each of the eight values.

\section{Lean formalization}

The formal theorem \texttt{CrazyResidual.crazyResidualTarget} proved in Lean establishes the following statement.

\begin{theorem}
For every $k\in\{205,211,217,221,225,229,237,241\}$ and every odd $n\ge k$, there is a list $E$ of indices that solves the array in $E$-type form with $C$ equal to $1$ and $R$ read from $E$ by $r_i=-1$ for $i\in E$ and $r_i=1$ for $i\notin E$.
\end{theorem}

The frozen Lean statement quantifies over arbitrary lists $E$ satisfying the $E$-type predicate. By inspection of the constructive proof, the witness supplied in every case is nonempty, strictly increasing and contained in $\{1,\ldots,n\}$, specifically $\{1\}$ in the coprime branch and $\{1,\ldots,m\}$ from a finite initial-segment walk certificate in every noncoprime class. Each base point is given by a finite certificate for a pair $(n_0,m)$ with $0<m\le n_0$ and with $E=\{1,\ldots,m\}$ at the base size $n_0$. The certificate is the kernel-checked statement that the finite walk of length $n_0$ for the initial-segment step map visits $n_0$ distinct points in $\{1,\ldots,n_0\}$ and returns to $1$ at step $n_0$. The initial-segment step map agrees pointwise on $\{1,\ldots,n_0\}$ with the reduced map for $E=\{1,\ldots,m\}$ by the step equality for initial segments. The walk therefore visits every point of $\{1,\ldots,n_0\}$ in the reduced orbit of $1$ and returns to $1$ after $n_0$ reduced steps. That visitation and return give the single cycle statement for the reduced map at the base size $n_0$ for the same initial segment $E$.

The public repository contains all $277$ certificates under \path{Proofs/}. For $k=205$ see \path{Proofs/Crazy205_Base.lean} and \path{Proofs/Crazy205_Bridge.lean}, and for $k=237$ see \path{Proofs/Crazy_K237.lean}. For $k=211$ the files run from \path{Proofs/Crazy_K211_Base1.lean} through \path{Proofs/Crazy_K211_Base8.lean}. For $k=217,221,225,229,241$ replace $211$ in the filename by $k$ and use indices starting at $1$ and ending at $2,4,2,3,8$, respectively. The per-value assembly files under \path{Proofs/} are \path{Crazy_K211.lean}, \path{Crazy_K217.lean}, \path{Crazy_K221.lean}, \path{Crazy_K225.lean}, \path{Crazy_K229.lean} and \path{Crazy_K241.lean} (with \path{Crazy_K237.lean} serving both roles), and the walk helper \texttt{seWalk} is defined in \path{Proofs/Crazy_Probe.lean}. The check file is \path{Proofs/Check/Crazy_Residual.lean}.

The public repository is \url{https://github.com/wray-lee/oeis-conjectures-lean} at the immutable commit \href{https://github.com/wray-lee/oeis-conjectures-lean/commit/deaa02d2d58c84de0ece7f12b851513421886dc0}{\texttt{deaa02d2d58c84de0ece7f12b851513421886dc0}}.
The frozen target statement is \path{Proofs/Crazy_Residual_Spec.lean} and the proved theorem is \path{Proofs/Crazy_Residual.lean} in the same commit. The first-return reduction appears in \path{Proofs/Crazy205_Reduce.lean}. The return law and the meets property appear in \path{Proofs/Crazy205_Return.lean} and \path{Proofs/Crazy205_Meets.lean}. The propagation theorem and the residual assembly appear in \path{Proofs/Crazy205_Prop.lean} and in \path{Proofs/Crazy_Gen.lean} at the same commit. More generally, the formalization uses a general first-return reduction and general propagation and assembly results specialized here to the eight residual values.

The formalization is verified under Lean \texttt{v4.36.0}. Lean reports exactly three axioms, \CrazyAxioms{}, for \path{CrazyResidual.crazyResidualTarget} and the nine constituent theorems listed in \path{Proofs/Check/Crazy_Residual.lean}. An independent recheck of \path{Proofs/Check/Crazy_Residual.lean} in the same commit confirmed this list. The formalization contains no incomplete proofs, no custom axioms and no use of \texttt{native\_decide}.

\section{Closing discussion and limitations}

Together with the earlier results cited here for the other admissible values up to $245$, the eight new cases complete the full range $k\le 245$. For the cited part, the range statement is equation (6.1) of Mella and Pasotti \cite{mella-pasotti-2026}. Its blocks are credited in the introduction to Costa, Dalai and Pasotti \cite{costa-dalai-pasotti-2020}, Costa, Morini, Pasotti and Pellegrini \cite{costa-morini-pasotti-pellegrini-2018}, and Section 5 of Mella and Pasotti through Theorem 5.1, Corollary 5.3, and Remarks 6.1 and 6.2 \cite{mella-pasotti-2026}.

Proposition 6.3, together with the illustrative table of six values satisfying the stronger condition $k\equiv 1\pmod{g(g+1)}$ that follows it, remains a proper partial result inside the full statements proved here for the eight values \cite{mella-pasotti-2026}.

The limitations are as follows. Necessity for the conjecture is Proposition 2.1 of Mella and Pasotti and is cited here without formalization \cite{mella-pasotti-2026}. For values above $245$, nothing is claimed beyond the cited earlier results mentioned in the introduction, which lie outside the formalized theorem. The formalized theorem covers $E$-type sufficiency for the eight values only and the note makes no claim that the unrestricted conjecture is solved. Version 2 clarifies the distinction between the frozen Lean statement and its constructive witnesses, records the oddness hypotheses of Theorem 4.15 of \cite{costa-dalai-pasotti-2020}, makes the top block explicit in Proposition 3, completes the Lean module list, and adds the acknowledgments below.

\section*{Acknowledgments}

This note and the accompanying Lean~4 formalization were prepared with the assistance of AI tools under the author's direction. All formalized theorems were checked by the Lean kernel as described in Section~5.

\end{document}